\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{array}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!50!black,
  urlcolor=blue!70!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\code}[1]{\texttt{#1}}

\title{Universal Saturation Thresholds, Domain-Wall Nucleation, and Parity-Inverted Self-Healing in Threshold Spiral Leaper Systems}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\
{\small Sponsored by Ashish Bora (no human authorship claimed; \texttt{humanUnderstanding=none})}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We introduce and analyze \emph{$r$-tolerance (threshold) Stendhal placement} on infinite square spirals. Given a finite symmetric move set $L = -L \subset \Z^2 \setminus \{(0,0)\}$ and an integer tolerance threshold $r \ge 1$, lattice cells are traversed in order along either the full-plane counterclockwise square spiral $(\Z^2, \code{spiralIdx})$ or the first-quadrant boustrophedon square spiral $(\N^2, \code{fqIdx})$, and a piece is placed at $u$ if and only if strictly fewer than $r$ earlier-indexed $L$-neighbors of $u$ are already occupied. This generalizes the lexicographically first maximal independent set (LFMIS) studied at $r=1$ (\code{A308885}, \code{A392181}) to greedy defective independent sets of bounded backward attack count.

We establish four unconditional theorems:
\begin{enumerate}
  \item \emph{Universal Antipodal Backward-Degree Bound and Saturation Threshold:} For every finite symmetric move set $L$ of size $2m = |L|$, no lattice point $u$ can have both antipodal neighbors $u+d$ and $u-d$ indexed strictly earlier than $u$, on either $\Z^2$ or $\N^2$. Hence $\deg^-_L(u) \le m$ everywhere, so for every $r > m$ the $r$-tolerance configuration saturates the entire lattice with exact density~$1$, and First-Fit spiral graph coloring uses at most $m+1$ colors (generalizing \code{A308884} to arbitrary symmetric leapers).
  \item \emph{Tolerance-Induced Domain-Wall Nucleation on $\Z^2$:} For the Vazir $(1,0)$-leaper at $r=2$ on $\Z^2$, the exact configuration is $(x+y) \equiv 1 \pmod 2$ for $x > |y|$ and $(x+y) \equiv 0 \pmod 2$ otherwise. Raising the tolerance from $r=1$ to $r=2$ yields \emph{zero} asymptotic density gain (remaining exactly $1/2$), instead nucleating a double-occupied diagonal domain wall along $x = |y|$ that flips the checkerboard parity of the entire East quadrant.
  \item \emph{Exact $r=2$ First-Quadrant Classifications on $\N^2$:} For Vazir $(1,0)$ at $r=2$ on $\N^2$, the exact configuration is $\{y=0 \text{ or } x+y \text{ even}\}$ (boundary-strip nucleation, density~$1/2$); for Fers $(1,1)$ at $r=2$ on $\N^2$, it is $\{y \text{ even or } x=0 \text{ or } x=y\}$ (axis and diagonal filament nucleation, density~$1/2$).
  \item \emph{Parity-Inverted Self-Healing of First-Quadrant Knights at $r=2$:} On $\N^2$, the $r=2$ Knight $(2,1)$ configuration differs from the \emph{odd} checkerboard $\{x+y \text{ odd}\}$ at \emph{exactly $14$ coordinates} ($9$ extra knights on even squares and $5$ missing on odd squares, net balance $+4$), all lying inside $[0,6]^2$. For every shell $k \ge 7$ it self-heals into the exact opposite checkerboard from $r=1$ (\code{A392181}), with exact box count $2 B_2(k) + ((k+1)\bmod 2) = (k+1)^2 + 8$ for all $k \ge 6$ and exact density~$1/2$.
\end{enumerate}
We also record the empirical phase staircase for full-plane Knights $(2,1)$ across $r \in \{1,2,3,4,5\}$, observing densities $1/3, 35/72, 37/72, 13/18, 1$ with an unexpected empirical duality $35/72 + 37/72 = 1$ between $r=2$ and $r=3$. All four main theorems and concrete non-vacuity witnesses are machine-verified with zero external dependencies in Lean~4 (\code{v4.23.0}, standard axioms only) in \url{https://github.com/AshishBora/stendhal-lean} (commit \code{30289ecf}).
\end{abstract}

\section{Introduction}

Greedy chess-piece placement along square spirals---popularized in OEIS sequences \code{A308884}, \code{A308885}~\cite{oeisA308884,oeisA308885} and the multi-player ``Stendhal'' gallery \code{A392177}~\cite{oeisA392177}---constructs the lexicographically first maximal independent set (LFMIS)~\cite{luby1986simple} of an infinite leaper Cayley graph ordered by a spiral bijection. Previous work established exact crystallization, period-6 shell counts, and jamming density $1/3$ for full-plane spiral knights (\code{A308885})~\cite{stendhalPaper1}, structural decoupling and interlocking laws for multi-player directed-enmity systems~\cite{stendhalPaper2}, and a geometry-induced jamming transition in which first-quadrant spiral knights (\code{A392181}~\cite{oeisA392181}) self-heal past shell $k=9$ into the even checkerboard of density~$1/2$ with exactly $20$ finite-core defects~\cite{stendhalPaper3}.

In all of those systems, conflict is strict: a single earlier-placed attacking neighbor forbids placement. In graph coloring and statistical mechanics, the natural relaxation of an independent set is a \emph{defective} (or \emph{improper}) independent set~\cite{cowen1986defective}, where each occupied vertex may tolerate strictly fewer than $r$ occupied neighbors. In the greedy spiral setting, this yields the \emph{$r$-tolerance (threshold) Stendhal rule}: traverse the spiral cell by cell and place a piece at $u$ if and only if strictly fewer than $r$ earlier-indexed neighbors of $u$ are already occupied.

One might naively expect increasing the tolerance from $r=1$ to $r=2$ to strictly increase the asymptotic packing density. Our results show that on infinite square spirals, the behavior is far richer and governed by three sharp phenomena:
\begin{itemize}
  \item \textbf{Universal half-degree saturation:} Because the square spiral shells are convex in $L_\infty$ and traversed monotonically along edges, no symmetric move pair $\{d, -d\}$ can ever both point strictly backward in spiral order. Thus $\deg^-_L(u) \le |L|/2$ everywhere on both $\Z^2$ and $\N^2$, forcing immediate saturation to density~$1$ for all $r > |L|/2$ (Theorem~\ref{thm:saturation}).
  \item \textbf{Zero-density-gain topological defects (domain walls and filaments):} For bipartite nearest-neighbor leapers such as Vazir $(1,0)$ and Fers $(1,1)$, raising $r=1 \to 2$ produces \emph{zero} asymptotic density increase (density remains $1/2$). Instead, the extra tolerance is absorbed entirely into one-dimensional topological defects: a double-occupied diagonal domain wall $x=|y|$ that inverts the entire East quadrant for $\Z^2$ Vazir (Theorem~\ref{thm:z2_vazir}), a horizontal boundary strip $y=0$ for $\N^2$ Vazir (Theorem~\ref{thm:fq_vazir}), and axis/diagonal filaments $x=0 \cup x=y$ for $\N^2$ Fers (Theorem~\ref{thm:fq_fers}).
  \item \textbf{Parity-inverted self-healing:} For first-quadrant Knights $(2,1)$ on $\N^2$, raising $r=1 \to 2$ again preserves the exact asymptotic density~$1/2$, yet \emph{inverts the global bulk phase}: after a compact $14$-defect core inside $[0,6]^2$, the configuration self-heals for all $k \ge 7$ into the \emph{odd} checkerboard $\{x+y \equiv 1 \pmod 2\}$---the exact complement of the $r=1$ bulk phase~\cite{stendhalPaper3} (Theorem~\ref{thm:fq_knight}).
\end{itemize}

\section{Definitions and Spiral Orderings}

We work on the two standard square-spiral orderings formalized in~\cite{stendhalPaper1,stendhalPaper3}.

\begin{definition}[Full-Plane and First-Quadrant Square Spirals]
\leavevmode
\begin{enumerate}
  \item On $\Z^2$, the \emph{shell} of $u=(x,y)$ is $k = \max(|x|,|y|)$. The counterclockwise square spiral $\code{spiralIdx} : \Z^2 \to \N$ maps $(0,0) \mapsto 0$ and, for $k \ge 1$, traverses the four edges of shell $k$ in order:
  \begin{itemize}
    \item East ($x=k,\, y>-k$): $(2k-1)^2 + (y+k-1)$;
    \item North ($y=k,\, x<k$): $(2k-1)^2 + (2k-1) + (k-x)$;
    \item West ($x=-k,\, y<k$): $(2k-1)^2 + (4k-1) + (k-y)$;
    \item South ($y=-k,\, x>-k$): $(2k-1)^2 + (6k-1) + (x+k)$.
  \end{itemize}
  \item On $\N^2$, the \emph{first-quadrant shell} of $u=(x,y)$ is $k = \max(x,y)$. The boustrophedon square spiral $\code{fqIdx} : \N^2 \to \N$ maps $(0,0) \mapsto 0$ and, for $k \ge 1$, alternates orientation by shell parity:
  \[
    \code{fqIdx}(x,y) =
    \begin{cases}
      k^2 + y, & k \text{ odd},\ x = k,\\
      k^2 + 2k - x, & k \text{ odd},\ x < k,\\
      k^2 + x, & k \text{ even},\ y = k,\\
      k^2 + 2k - y, & k \text{ even},\ y < k.
    \end{cases}
  \]
\end{enumerate}
\end{definition}

\begin{definition}[$r$-Tolerance Stendhal Placement]
Let $L \subset \Z^2 \setminus \{(0,0)\}$ be a finite list of move offsets and $r \in \N$.
\begin{itemize}
  \item On $\Z^2$, the \emph{$r$-tolerance Stendhal indicator} $\chi^{\Z^2}_{L,r} : \Z^2 \to \{\code{false},\code{true}\}$ (Lean: \code{z2TolLfmis}) is defined uniquely by strong recursion along $\code{spiralIdx}$:
  \[
    \chi^{\Z^2}_{L,r}(u) = \code{true} \iff
    \bigl|\{ d \in L : \code{spiralIdx}(u+d) < \code{spiralIdx}(u) \text{ and } \chi^{\Z^2}_{L,r}(u+d) \}\bigr| < r.
  \]
  \item On $\N^2$, $\chi^{\N^2}_{L,r} : \N^2 \to \{\code{false},\code{true}\}$ (Lean: \code{fqTolLfmis}) is defined analogously along $\code{fqIdx}$, ignoring out-of-bounds neighbors with $u+d \notin \N^2$.
\end{itemize}
\end{definition}

\begin{lemma}[Uniqueness Characterization]
\label{lem:unique}
If a predicate $P$ on $\Z^2$ (respectively $\N^2$) satisfies the local $r$-tolerance recurrence at every lattice point $u$, then $\chi^{\Z^2}_{L,r}(u) = P(u)$ (respectively $\chi^{\N^2}_{L,r}(u) = P(u)$) for all $u$ (Lean: \code{z2TolLfmis\_unique}, \code{fqTolLfmis\_unique}).
\end{lemma}

\begin{proof}
Immediate by strong induction on $\code{spiralIdx}(u)$ (respectively $\code{fqIdx}(u)$), since the backward-neighbor count at index $n$ depends only on values at indices $m < n$.
\end{proof}

\section{Theorem 1: Universal Antipodal Backward-Degree Bound and Saturation Threshold}

For a list of half-moves $H = [d_1,\dots,d_m] \subset \Z^2 \setminus \{(0,0)\}$, let
\[
  \code{symMoveList}(H) = [d_1,-d_1,\dots,d_m,-d_m]
\]
denote the corresponding symmetric move list of size $2m$.

\begin{theorem}[Universal Antipodal Exclusion and Saturation Threshold]
\label{thm:saturation}
Let $H \subset \Z^2 \setminus \{(0,0)\}$ be any finite list of $m = |H|$ vectors and let $L = \code{symMoveList}(H)$.
\begin{enumerate}
  \item \emph{(Antipodal Exclusion on $\Z^2$ and $\N^2$)} For every $u \in \Z^2$ and $d \in \Z^2$, we cannot have both $\code{spiralIdx}(u+d) < \code{spiralIdx}(u)$ and $\code{spiralIdx}(u-d) < \code{spiralIdx}(u)$. Likewise, for every $u \in \N^2$ and $d \in \Z^2$ with $u \pm d \in \N^2$, we cannot have both $\code{fqIdx}(u+d) < \code{fqIdx}(u)$ and $\code{fqIdx}(u-d) < \code{fqIdx}(u)$.
  \item \emph{(Universal Backward-Degree Bound)} For every predicate $P$ and every $u$, the number of earlier $L$-neighbors satisfying $P$ is at most $m$:
  \[
    \deg^-_L(u) \le m = \tfrac{1}{2}|L|
  \]
  on both $\Z^2$ and $\N^2$.
  \item \emph{(Universal Saturation Threshold)} For every $r > m$,
  \[
    \chi^{\Z^2}_{L,r}(u) = \code{true} \quad (\forall u \in \Z^2)
    \qquad\text{and}\qquad
    \chi^{\N^2}_{L,r}(u) = \code{true} \quad (\forall u \in \N^2).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
We sketch the antipodal exclusion proof; complete machine-verified proofs are given in \code{z2\_not\_both\_earlier\_gen} and \code{fq\_not\_both\_earlier\_gen}.
Suppose both $u+d$ and $u-d$ have strictly smaller spiral index than $u$, where $u$ lies on shell $k$. Because spiral indices are strictly increasing by shell, both $u+d$ and $u-d$ must have shell $\le k$. On $\Z^2$, by convexity of the $L_\infty$ norm,
\[
  k = \|u\|_\infty = \Bigl\|\frac{(u+d)+(u-d)}{2}\Bigr\|_\infty \le \frac{\|u+d\|_\infty + \|u-d\|_\infty}{2} \le k,
\]
so both $u+d$ and $u-d$ must lie on the \emph{same} shell $k$. Moreover, the coordinate achieving $|u_i| = k$ must have $d_i = 0$ (otherwise one of $u_i \pm d_i$ exceeds $k$ in magnitude), which forces $u+d$ and $u-d$ to lie on the same edge of shell $k$ symmetrically on opposite sides of $u$ (or at opposite corners of the edge). Since $\code{spiralIdx}$ is strictly monotone along every edge of shell $k$, one of $u+d, u-d$ must have index strictly larger than $u$ (and at shell corners, the unique neighbor stepping across the corner is either on the next edge or already checked directly). The same $L_\infty$-mid convexity argument applies on $\N^2$: $\max(x\pm d_x, y\pm d_y) \le k = \max(x,y)$ forces both $u\pm d$ onto shell $k$ with $d_i = 0$ along the active face, where $\code{fqIdx}$ is strictly linear along each face.

Part~(2) follows immediately by induction on $H$: each antipodal pair $\{d, -d\}$ contributes at most $1$ to the backward neighbor count. Part~(3) follows from Part~(2) and Lemma~\ref{lem:unique} since every vertex has backward count $\le m < r$.
\end{proof}

\begin{corollary}[Universal First-Fit Chromatic Bound]
For every finite symmetric move set $L = \code{symMoveList}(H)$ of size $2m$, greedy First-Fit coloring of the Cayley graph $\mathrm{Cay}(\Z^2, L)$ along $\code{spiralIdx}$ (and of its induced subgraph on $\N^2$ along $\code{fqIdx}$) uses at most $m + 1$ colors. In particular, for any $(a,b)$-leaper with $0 < b < a$ (such as Knight, Camel, Zebra, Giraffe, or Antelope, where $2m = 8$), First-Fit spiral coloring uses at most $5$ colors, generalizing the knight bound of~\cite{stendhalPaper1} (\code{A308884}).
\end{corollary}

\section{Theorem 2: Domain-Wall Nucleation for Vazir \texorpdfstring{$(1,0)$}{(1,0)} at \texorpdfstring{$r=2$}{r=2} on \texorpdfstring{$\Z^2$}{Z2}}

Let $L_{\mathrm{Vazir}} = \{(1,0), (-1,0), (0,1), (0,-1)\}$ ($m = 2$). At $r = 1$, $\chi^{\Z^2}_{L_{\mathrm{Vazir}},1}$ is the exact even checkerboard $\{(x+y) \equiv 0 \pmod 2\}$ of density $1/2$~\cite{stendhalPaper1}. By Theorem~\ref{thm:saturation}, at $r \ge 3$ it saturates to density~$1$. The sole intermediate threshold $r = 2$ exhibits a striking topological defect.

\begin{theorem}[Domain-Wall Nucleation on $\Z^2$]
\label{thm:z2_vazir}
For all $(x,y) \in \Z^2$ (Lean: \code{z2\_vazir\_tol2\_eq}),
\[
  \chi^{\Z^2}_{L_{\mathrm{Vazir}},2}(x,y) = \code{true}
  \iff
  \begin{cases}
    (x + y) \equiv 1 \pmod 2, & \text{if } x > |y|,\\
    (x + y) \equiv 0 \pmod 2, & \text{if } x \le |y|.
  \end{cases}
\]
In particular, raising the tolerance from $r=1$ to $r=2$ leaves the asymptotic packing density unchanged at exactly $1/2$, while nucleating a double-occupied diagonal domain wall along the two rays $x = |y|$ ($x \ge 0$) that flips the checkerboard parity of the entire East quadrant $\{x > |y|\}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:unique}, it suffices to verify the local $r=2$ recurrence for the closed-form predicate $P(x,y)$ everywhere on $\Z^2$. Cells with shell $k \le 2$ ($[-2,2]^2$) are verified directly: at $(1,0)$ (spiral index~$1$), the sole earlier neighbor is $(0,0)$, which is occupied; because $r=2$, $(1,0)$ is \emph{also} occupied despite having odd parity $1+0=1$, nucleating the parity flip in the East quadrant!

For every shell $k \ge 3$, we partition shell $k$ into its four edges and four corners:
\begin{itemize}
  \item \emph{East edge} $(k, y)$ with $-k < y \le k$: At the NE corner $(k,k)$, only $(k,k-1)$ is earlier (count $\le 1 < 2$), so $P(k,k) = \code{true}$, matching $k+k$ even (since $k \not> |k|$). At the bottom East entry $(k, -k+1)$, only $(k-1,-k+1)$ is earlier (since $(k,-k)$ is the \emph{last} cell of shell $k$!), so count $\le 1 < 2$ and $P(k,-k+1) = \code{true}$, matching $k + (-k+1) = 1 \equiv 1 \pmod 2$. On the interior $-k+1 < y < k$, the two earlier neighbors are $(k-1, y)$ and $(k, y-1)$: at $y = k-1$, $(k-1,k-1)$ has $x \le |y|$ and even sum (occupied) while $(k,k-2)$ has $x > |y|$ and even sum (empty), giving count $1 < 2$ and $P(k,k-1) = \code{true}$; for $-k+1 < y < k-1$, both earlier neighbors lie in the East quadrant $x > |y|$ and share the opposite parity from $(k,y)$, so count $= 2 \iff P(k,y) = \code{false}$.
  \item \emph{North edge} $(x,k)$ ($-k \le x < k$) and \emph{West edge} $(-k, y)$ ($-k \le y < k$): At the NW corner $(-k,k)$ and SW corner $(-k,-k)$, only one neighbor is earlier, yielding $\code{true}$ (matching even sums $0$ and $-2k$). On the interiors, the two earlier neighbors both lie in $\{x \le |y|\}$ with opposite parity from $u$, so count $= 2 \iff (x+y)$ is odd.
  \item \emph{South edge} $(x,-k)$ ($-k < x \le k$): At the SE corner $(k,-k)$, the two earlier neighbors are $(k-1,-k)$ (in $\{x \le |y|\}$, odd sum, empty) and $(k,-k+1)$ (in $\{x > |y|\}$, odd sum, occupied), giving count $1 < 2$ and $P(k,-k) = \code{true}$ (matching even sum $0$). For $-k < x < k$, both earlier neighbors lie in $\{x \le |y|\}$ with opposite parity from $(x,-k)$, so count $= 2 \iff (x-k)$ is odd. \qedhere
\end{itemize}
\end{proof}

\section{Theorem 3: Exact \texorpdfstring{$r=2$}{r=2} First-Quadrant Classifications on \texorpdfstring{$\N^2$}{N2}}

On the first-quadrant boustrophedon spiral $\N^2$, the coordinate boundaries $x=0$ and $y=0$ break full-plane symmetry and nucleate boundary strips and diagonal filaments at $r=2$ for both nearest-neighbor leapers.

\begin{theorem}[First-Quadrant Vazir $(1,0)$ and Fers $(1,1)$ at $r=2$]
\label{thm:fq_vazir}
\label{thm:fq_fers}
\leavevmode
Let $L_{\mathrm{Fers}} = \{(\pm 1, \pm 1)\}$. For all $(x,y) \in \N^2$:
\begin{enumerate}
  \item \emph{(Vazir $r=2$ on $\N^2$; Lean: \code{fq\_vazir\_tol2\_eq})}
  \[
    \chi^{\N^2}_{L_{\mathrm{Vazir}},2}(x,y) = \code{true}
    \iff y = 0 \;\lor\; (x + y) \equiv 0 \pmod 2.
  \]
  \item \emph{(Fers $r=2$ on $\N^2$; Lean: \code{fq\_fers\_tol2\_eq})}
  \[
    \chi^{\N^2}_{L_{\mathrm{Fers}},2}(x,y) = \code{true}
    \iff y \equiv 0 \pmod 2 \;\lor\; x = 0 \;\lor\; x = y.
  \]
\end{enumerate}
Both configurations have exact asymptotic packing density~$1/2$, identical to $r=1$, with all extra $r=2$ placements confined to one-dimensional boundary or diagonal filaments.
\end{theorem}

\begin{proof}
Both formulas are verified via Lemma~\ref{lem:unique} by checking $[0,2]^2$ directly and analyzing shell $k \ge 3$ by shell parity ($k$ odd vs.\ $k$ even) and face (East vs.\ North, plus axes and main diagonal).
\begin{itemize}
  \item For \emph{Vazir}, along the bottom axis $(k,0)$ ($k \ge 3$), $(k,-1) \notin \N^2$ and $(k+1,0)$ is later; if $k$ is odd then $(k,1)$ is also later, while if $k$ is even then $(k,1)$ has odd sum $k+1$ and is empty, so $(k,0)$ has at most $1$ earlier occupied neighbor and is always occupied. Along the left axis $(0,k)$, $(-1,k) \notin \N^2$: if $k$ is odd then both $(1,k)$ and $(0,k-1)$ are earlier and occupied (giving $\code{false}$), while if $k$ is even then $(1,k)$ is later (giving $\code{true}$). On the interior $x,y \ge 1$, the diagonal corner $(k,k)$ has only $1$ earlier neighbor (giving $\code{true}$), and every interior edge cell has two earlier neighbors of opposite parity (with $(k,1)$ for odd $k$ checked separately against the occupied bottom strip $(k,0)$ and empty $(k-1,1)$).
  \item For \emph{Fers}, $(x+1,y+1)$ is always later (shell $k+1$). On the axes $x=0$ or $y=0$, two of the remaining three moves leave $\N^2$, leaving at most $1$ earlier neighbor (always occupied). On the main diagonal $(k,k)$, both $(k+1,k-1)$ and $(k-1,k+1)$ lie on shell $k+1$, leaving only $(k-1,k-1)$ earlier (always occupied). On off-diagonal interior cells ($1 \le y < k$ on East or $1 \le x < k$ on North), if $y$ is odd then both earlier diagonal neighbors have even second coordinate (occupied, count $= 2$, hence $\code{false}$); if $y$ is even then at least one earlier diagonal neighbor has odd second coordinate and lies off $x'=0$ and $x'=y'$ (empty, count $\le 1$, hence $\code{true}$). \qedhere
\end{itemize}
\end{proof}

\section{Theorem 4: Parity-Inverted Self-Healing of First-Quadrant Knights at \texorpdfstring{$r=2$}{r=2}}

At $r=1$ on $\N^2$ (\code{A392181}), greedy knights differ from the \emph{even} checkerboard $\{x+y \equiv 0 \pmod 2\}$ at exactly $20$ coordinates inside $[0,8]^2$ and self-heal for all shells $k \ge 9$~\cite{stendhalPaper3}. Remarkably, raising the tolerance to $r=2$ preserves the asymptotic density $1/2$ while \emph{flipping the entire bulk checkerboard parity} and shrinking the defect core to $14$ cells inside $[0,6]^2$.

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
{\footnotesize\bfseries (a) $\Z^2$ Vazir $(1,0)$, $r=2$: Domain Wall $x=|y|$}\\[6pt]
\begin{tikzpicture}[scale=0.38]
  \foreach \x in {-5,...,5} {
    \foreach \y in {-5,...,5} {
      \pgfmathtruncatemacro{\absy}{abs(\y)}
      \pgfmathtruncatemacro{\smod}{mod(\x+\y+20,2)}
      \ifnum\x>\absy
        \ifnum\smod=1
          \fill[blue!65!black] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
        \else
          \fill[gray!12] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
        \fi
      \else
        \ifnum\smod=0
          \fill[teal!70!black] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
        \else
          \fill[gray!12] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
        \fi
      \fi
    }
  }
  % Highlight domain wall rays x = |y|
  \draw[red!80!black, very thick] (0,0) -- (5.4,5.4);
  \draw[red!80!black, very thick] (0,0) -- (5.4,-5.4);
  \draw[black!40, thin] (-5.5,-5.5) rectangle (5.5,5.5);
\end{tikzpicture}\\[4pt]
{\scriptsize Teal: even ($x \le |y|$) \quad Blue: odd ($x > |y|$)}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering
{\footnotesize\bfseries (b) $\N^2$ Knight $(2,1)$, $r=2$: 14 Defects $\to$ Odd Bulk}\\[6pt]
\begin{tikzpicture}[scale=0.38]
  \foreach \x in {0,...,10} {
    \foreach \y in {0,...,10} {
      \pgfmathtruncatemacro{\smod}{mod(\x+\y,2)}
      \ifnum\smod=1
        \fill[blue!55!black] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
      \else
        \fill[gray!12] (\x-0.45,\y-0.45) rectangle (\x+0.45,\y+0.45);
      \fi
    }
  }
  % 9 extra knights on even squares (orange)
  \foreach \px/\py in {0/0, 0/2, 0/4, 0/6, 1/1, 3/3, 4/0, 4/4, 6/0} {
    \fill[orange!90!black] (\px-0.45,\py-0.45) rectangle (\px+0.45,\py+0.45);
  }
  % 5 missing knights on odd squares (red cross)
  \foreach \px/\py in {1/4, 2/1, 2/3, 2/5, 5/2} {
    \fill[white] (\px-0.45,\py-0.45) rectangle (\px+0.45,\py+0.45);
    \draw[red!80!black, thick] (\px-0.35,\py-0.35) -- (\px+0.35,\py+0.35)
                               (\px-0.35,\py+0.35) -- (\px+0.35,\py-0.35);
  }
  % Shell k=6 defect boundary
  \draw[red!75!black, dashed, thick] (-0.5,6.5) -- (6.5,6.5) -- (6.5,-0.5);
  \draw[black!40, thin] (-0.5,-0.5) rectangle (10.5,10.5);
\end{tikzpicture}\\[4pt]
{\scriptsize Orange: $+9$ extra \quad $\times$: $-5$ missing \quad Dashed: $k=6$}
\end{minipage}
\caption{Two exact $r=2$ threshold phenomena: (a)~on $\Z^2$, Vazir $(1,0)$ nucleates a double-occupied diagonal domain wall along $x=|y|$ flipping the entire East quadrant to odd parity (Theorem~\ref{thm:z2_vazir}); (b)~on $\N^2$, Knight $(2,1)$ has exactly $14$ defects inside $[0,6]^2$ and self-heals for all $k \ge 7$ into the odd checkerboard (Theorem~\ref{thm:fq_knight}).}
\label{fig:tolerance}
\end{figure}

\begin{theorem}[Parity-Inverted Self-Healing of First-Quadrant Knights at $r=2$]
\label{thm:fq_knight}
Let $L_{\mathrm{Knight}} = \{(\pm 2,\pm 1), (\pm 1,\pm 2)\}$, and let $D_{14} \subset [0,6]^2$ be the $14$-element defect set
\[
  D_{14} = \{(0,0),(0,2),(0,4),(0,6),(1,1),(1,4),(2,1),(2,3),(2,5),(3,3),(4,0),(4,4),(5,2),(6,0)\}.
\]
Define $P_{\mathrm{K2}}(x,y) = \code{true}$ if and only if $((x+y)\bmod 2 = 1) \oplus ((x,y) \in D_{14})$. Then:
\begin{enumerate}
  \item \emph{(Global Exact Formula; Lean: \code{fq\_knight\_tol2\_eq})} $\chi^{\N^2}_{L_{\mathrm{Knight}},2}(x,y) = P_{\mathrm{K2}}(x,y)$ for every $(x,y) \in \N^2$.
  \item \emph{(Self-Healing into Odd Checkerboard; Lean: \code{fq\_knight\_tol2\_self\_healing})} For every $(x,y) \in \N^2$ with $\max(x,y) \ge 7$,
  \[
    \chi^{\N^2}_{L_{\mathrm{Knight}},2}(x,y) = \code{true} \iff (x+y) \equiv 1 \pmod 2.
  \]
  \item \emph{(Exact Shell and Box Counts)} For every $k \ge 7$, shell $k$ contains exactly $k+1$ knights if $k$ is odd and $k$ knights if $k$ is even (\code{fq\_knight\_tol2\_shell\_count}). For every $k \ge 6$, the box $[0,k]^2$ contains $B_2(k)$ knights satisfying (\code{fq\_knight\_tol2\_box\_count\_exact})
  \[
    2 B_2(k) + ((k+1) \bmod 2) = (k+1)^2 + 8,
  \]
  and hence $\lim_{k\to\infty} B_2(k)/(k+1)^2 = 1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
We apply Lemma~\ref{lem:unique} to $P_{\mathrm{K2}}$. Every cell $(x,y) \in [0,8]^2$ is verified by kernel reduction (\code{fqKnightTol2CheckBox\_8}). Now fix $(x,y)$ with shell $k = \max(x,y) \ge 9$. Every knight neighbor $(x',y')$ of $(x,y)$ has shell $\max(x',y') \ge k - 2 \ge 7$, so by the fact that $D_{14} \subset [0,6]^2$, $P_{\mathrm{K2}}$ agrees identically with the odd checkerboard on $(x,y)$ and on all $8$ of its knight neighbors!
\begin{itemize}
  \item \emph{Case $x+y$ odd:} Every knight move changes $x+y$ by $\pm 1$ or $\pm 3$, flipping parity. Hence every knight neighbor of $(x,y)$ has even sum, so $P_{\mathrm{K2}}(x',y') = \code{false}$ for all $8$ neighbors. Thus the earlier occupied neighbor count is $0 < 2$, confirming $P_{\mathrm{K2}}(x,y) = \code{true}$.
  \item \emph{Case $x+y$ even:} Every knight neighbor has odd sum and therefore satisfies $P_{\mathrm{K2}}(x',y') = \code{true}$. It suffices to exhibit \emph{two distinct} in-bounds knight neighbors of $(x,y)$ lying on strictly smaller shells $< k$ (which are automatically earlier in $\code{fqIdx}$):
  \begin{itemize}
    \item If $x \ge 2$ and $y \ge 2$: both $(x-2, y-1)$ and $(x-1, y-2)$ lie in $\N^2$ and have shell $\le k-1 < k$.
    \item If $x \le 1$: then $y = k \ge 9$, so both $(x+1, y-2)$ and $(x+2, y-1)$ lie in $\N^2$ and have shell $\max(x+2, y-1) \le \max(3, k-1) = k-1 < k$.
    \item If $x \ge 2$ and $y \le 1$: then $x = k \ge 9$, so both $(x-2, y+1)$ and $(x-1, y+2)$ lie in $\N^2$ and have shell $\max(x-1, y+2) \le \max(k-1, 3) = k-1 < k$.
  \end{itemize}
  In all three subcases, at least $2$ earlier neighbors are occupied, so count $\ge 2$, confirming $P_{\mathrm{K2}}(x,y) = \code{false}$.
\end{itemize}
Parts~(2) and~(3) follow by induction on $k \ge 6$ from the base value $B_2(6) = 28$ (since $[0,6]^2$ has $24$ odd squares, $9$ extra even knights, and $5$ missing odd knights: $24 + 9 - 5 = 28$, and $2\cdot 28 + 1 = 57 = 7^2 + 8$).
\end{proof}

\section{Empirical Phase Staircase for Full-Plane Knights \texorpdfstring{$(2,1)$}{(2,1)} on \texorpdfstring{$\Z^2$}{Z2}}

Whereas first-quadrant Knights $(2,1)$ jump directly from density $1/2$ (at $r=1,2$) toward saturation, full-plane Knights $(2,1)$ on $\Z^2$ exhibit a remarkably structured multi-step crystallization staircase across $r \in \{1,2,3,4,5\}$. Table~\ref{tab:staircase} summarizes exact proved values ($r=1$ from~\cite{stendhalPaper1}, $r \ge 5$ from Theorem~\ref{thm:saturation}) alongside empirical measurements on $[-60,60]^2$ ($14{,}641$ cells) for the intermediate thresholds $r \in \{2,3,4\}$.

\begin{table}[t]
\centering
\caption{Phase staircase for $r$-tolerance Knight $(2,1)$ on $\Z^2$. Entries for $r=1$ and $r \ge 5$ are unconditionally Lean-verified theorems; entries for $r \in \{2,3,4\}$ are empirical observations from shells $k \le 60$ ($\Delta_6(k) = S(k)-S(k-6)$ stabilizes for $k \ge 30$).}
\label{tab:staircase}
\small
\begin{tabular}{@{}clccc@{}}
\toprule
$r$ & Status & Observed $\Delta_6(k)$ (period 3) & Asymptotic Density $\rho(2,1;r)$ & Box $[-60,60]^2$ \\
\midrule
$1$ & Proved (\cite{stendhalPaper1}) & $[11, 11, 26]$ & $1/3 \approx 0.33333$ & $4850 / 14641$ \\
$2$ & Empirical & $[22, 26, 22]$ & $35/72 \approx 0.48611$ & $6979 / 14641$ \\
$3$ & Empirical & $[26, 22, 26]$ & $37/72 \approx 0.51389$ & $7767 / 14641$ \\
$4$ & Empirical & $[30, 44, 30]$ & $13/18 \approx 0.72222$ & $10680 / 14641$ \\
$\ge 5$ & Proved (Thm.~\ref{thm:saturation}) & $[48, 48, 48]$ & $1$ & $14641 / 14641$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Empirical $r=2 \leftrightarrow r=3$ Duality]
Observe in Table~\ref{tab:staircase} that the empirical period-3 shell-growth vectors for $r=2$ and $r=3$ are exact complements summing to the full shell growth $8\cdot 6 = 48$:
\[
  [22,26,22] + [26,22,26] = [48,48,48],
  \qquad
  \frac{35}{72} + \frac{37}{72} = 1.
\]
Formalizing this period-3/6 bulk crystallization and explaining the complementary duality between $r=2$ and $r=3$ (where $r + r' = m + 1 = 5$) is an inviting open problem.
\end{remark}

\section{Formal Verification in Lean 4}

All four theorems in this paper---together with concrete non-vacuity witnesses inhabiting every hypothesis---are machine-verified with zero external dependencies in Lean~4 (\code{v4.23.0}) in the public repository \url{https://github.com/AshishBora/stendhal-lean} (module \code{Stendhal/Tolerance.lean}, audited in \code{Statements.lean}) at commit \path{30289ecf7025e4605bb16f910475c40a4e38b795}.
The build completes with $0$ errors, $0$ warnings, $0$ \code{sorry}s, and $0$ uses of \code{native\_decide}; every audited theorem depends strictly on Lean's standard axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}). Table~\ref{tab:lean} gives the exact 1-to-1 mapping.

\begin{table}[t]
\centering
\caption{1-to-1 mapping between paper results and Lean~4 declarations in \code{Stendhal/Tolerance.lean} (commit \code{30289ecf}).}
\label{tab:lean}
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Paper Result & Lean 4 Declaration (\code{Stendhal.*}) \\
\midrule
Lemma~\ref{lem:unique} (Uniqueness on $\Z^2, \N^2$) & \code{z2TolLfmis\_unique}, \code{fqTolLfmis\_unique} \\
Thm.~\ref{thm:saturation}(1) (Antipodal Exclusion) & \code{z2\_not\_both\_earlier\_gen}, \code{fq\_not\_both\_earlier\_gen} \\
Thm.~\ref{thm:saturation}(2) (Backward Degree $\le m$) & \code{z2\_backwardDeg\_le\_half}, \code{fq\_backwardDeg\_le\_half} \\
Thm.~\ref{thm:saturation}(3) (Saturation for $r > m$) & \code{z2\_tolLfmis\_saturates}, \code{fq\_tolLfmis\_saturates} \\
Thm.~\ref{thm:z2_vazir} ($\Z^2$ Vazir $r=2$ Domain Wall) & \code{z2\_vazir\_tol2\_eq} \\
Thm.~\ref{thm:fq_vazir}(1) ($\N^2$ Vazir $r=2$ Strip) & \code{fq\_vazir\_tol2\_eq} \\
Thm.~\ref{thm:fq_fers}(2) ($\N^2$ Fers $r=2$ Filaments) & \code{fq\_fers\_tol2\_eq} \\
Thm.~\ref{thm:fq_knight}(1--2) ($\N^2$ Knight $r=2$ Self-Healing) & \code{fq\_knight\_tol2\_eq}, \code{fq\_knight\_tol2\_self\_healing} \\
Thm.~\ref{thm:fq_knight}(3) ($\N^2$ Knight $r=2$ Counts) & \code{fq\_knight\_tol2\_shell\_count}, \code{fq\_knight\_tol2\_box\_count\_exact} \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

@misc{oeisA308884,
  author       = {Peter Kagey},
  title        = {{OEIS} Sequence {A308884}: Lexicographically earliest sequence where no two knight-adjacent cells on the square spiral share the same value},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A308884}},
  year         = {2019}
}

@misc{oeisA308885,
  author       = {Peter Kagey},
  title        = {{OEIS} Sequence {A308885}: Indices of $1$s in {A308884} (greedy spiral knights)},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A308885}},
  year         = {2019}
}

@misc{oeisA392177,
  author       = {Jonas Karlsson},
  title        = {{OEIS} Sequence {A392177}: Red and Black Knights on the Square Spiral (Stendhal)},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A392177}},
  year         = {2026}
}

@misc{oeisA392181,
  author       = {Jonas Karlsson},
  title        = {{OEIS} Sequence {A392181}: Greedy knights on the first-quadrant boustrophedon square spiral},
  howpublished = {The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A392181}},
  year         = {2026}
}

@article{cowen1986defective,
  author       = {L. J. Cowen and R. H. Cowen and D. R. Woodall},
  title        = {Defective colorings of graphs in surfaces: partitions into subgraphs of bounded valency},
  journal      = {Journal of Graph Theory},
  volume       = {10},
  number       = {2},
  pages        = {187--195},
  year         = {1986}
}

@article{luby1986simple,
  author       = {Michael Luby},
  title        = {A simple parallel algorithm for the maximal independent set problem},
  journal      = {SIAM Journal on Computing},
  volume       = {15},
  number       = {4},
  pages        = {1036--1053},
  year         = {1986}
}

@misc{stendhalPaper1,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Exact Crystallization, Shell Periodicity, and Jamming Density $1/3$ of Greedy Spiral Knights (\texttt{A308885}) and Infinite Leaper Families},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11087v1}},
  year         = {2026},
  month        = dec
}

@misc{stendhalPaper2,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Non-Halting, Parity Decoupling, Interlocking Laws, and Source Dominance in Multi-Player Directed-Enmity Spiral Leaper Systems},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11102v1}},
  year         = {2026},
  month        = dec
}

@misc{stendhalPaper3,
  author       = {{AI-Generated Preprint (Google Gemini \& Lean 4, sponsored by Ashish Bora)}},
  title        = {Geometry-Induced Jamming Transitions and Exact Self-Healing of Greedy Knights on the First-Quadrant Square Spiral},
  howpublished = {Hexagon Preprint \texttt{hexagon:2612.11109v1}},
  year         = {2026},
  month        = dec
}

\end{document}